\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Finite attainment in Révész's cosine extremal problem},
  pdfauthor={Mingon Kim},pdfsubject={Harmonic analysis}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\begin{document}
\begin{center}
{\LARGE Finite attainment in R\'ev\'esz's cosine extremal problem\par}
\vspace{10pt}
{\large Mingon Kim\par}
\vspace{2pt}
{\small Independent Researcher\par
\href{mailto:nut40000000@gmail.com}{\texttt{nut40000000@gmail.com}}\par}
\end{center}
\begin{abstract}
Among nonnegative continuous cosine series with constant term \(1\), first
coefficient \(a\), and nonnegative higher coefficients, consider the infimum
of the value at zero. A trigonometric polynomial attains this infimum exactly
when \(|a|\leq 4/3\). Outside this interval every admissible polynomial can
be improved by introducing one higher frequency, chosen by simultaneous
approximation at its zeros. This answers the finite-degree question of
R\'ev\'esz, including the case \(a=1.85\). As a consequence, every admissible
polynomial has objective strictly above Landau's infimum \(V\). An explicit
sum of two squared moduli of degree \(126\) gives \(V<34.488157\).
\end{abstract}
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 42A05. Secondary 42A82, 11N05.\\
\textit{Keywords.} Nonnegative trigonometric polynomials, extremal Fourier
series, Landau's constant.

\section{The fixed-coefficient problem}
Write \(\T=\mathbb R/(2\pi\mathbb Z)\). For real \(a\), let \(\F(a)\) be the
class of continuous functions on \(\T\) with a cosine expansion
\begin{equation}\label{eq:class}
  f(x)=1+a\cos x+\sum_{j=2}^{\infty} b_j\cos(jx),\qquad
  b_j\geq 0,\qquad f(x)\geq 0\quad(x\in\T).
\end{equation}
The Fourier-coefficient formulation gives the same class. Indeed, the
Fej\'er means at zero converge to \(f(0)\), and their tail weights
\((1-j/(n+1))_+\) increase to \(1\) for each \(j\). Monotone convergence
gives \(\sum_{j\geq2} b_j=f(0)-1-a\). The series therefore converges
absolutely and uniformly to \(f\) by Fourier uniqueness.
For \(\F(a)\ne\varnothing\), put
\(\alpha(a)=\inf_{f\in\F(a)}f(0)\). Let \(\F_N(a)\) be its subclass of
polynomials of degree at most \(N\), and put
\(\alpha_N(a)=\inf_{P\in\F_N(a)}P(0)\) whenever this subclass is nonempty.

R\'ev\'esz records attainment in the continuous class and, for \(1\leq a<2\),
equality of its infimum with the infimum over all degrees
\cite[(1.9)--(1.12)]{R07}. He asks whether, for each individual \(a\), some
finite degree attains that value and singles out \(a=1.85\)
\cite[p.~158, Question~2]{R07}. For \(1\leq a\leq4/3\), Arestov and
Kondrat'ev \cite{AK90} obtained \(\alpha_N(a)=2a\) for \(N\geq2\), with a
quadratic extremizer. For \(a>4/3\) they proved \(\alpha_N(a)>2a\) at each
feasible degree \cite[(0.15)--(0.16)]{A92}. R\'ev\'esz gave explicit
extremizers for \(|a|\leq4/3\) and strict bounds on \(\alpha(a)\) beyond
that interval \cite[Proposition~4.4]{R95}. We compare \(\alpha_N(a)\)
directly with \(\alpha(a)\) by perturbing each finite competitor at its zeros.

\begin{theorem}\label{th:main}
For \(a\) with \(\F(a)\ne\varnothing\), a trigonometric polynomial attains
\(\alpha(a)\) if and only if \(|a|\leq4/3\). If \(|a|>4/3\), then
\(\alpha_N(a)>\alpha(a)\) for each \(N\) with \(\F_N(a)\ne\varnothing\).
\end{theorem}

\subsection*{AI Declaration}
OpenAI Codex (GPT-6) identified the problem, developed the mathematical
argument, searched for the numerical certificate, wrote the verification
code and drafted this manuscript. Mingon Kim directed the search,
questioned the comparison with the published parameter ranges and requested
formal verification.

\clearpage
\section{Improving a finite polynomial}
Let \(P\in\F_N(a)\), and let \(H=\sum_{j=2}^{N}b_j\) be the mass of its
higher coefficients. The amount by which \(H\) exceeds \(|a|-1\) gives room
for a strict improvement.

\begin{lemma}\label{lem:mass}
If \(s=|a|>4/3\), then \(H>s-1\).
\end{lemma}
\begin{proof}
Take \(x_0=\pi\) for \(a>0\) and \(x_0=0\) for \(a<0\). Then
\(0\leq P(x_0)\leq 1-s+H\). If \(H=s-1\), both inequalities are
equalities. Thus \(P(x_0)=0\), and \(\cos(jx_0)=1\) whenever \(b_j>0\).
At a minimum the second derivative is nonnegative, whereas
\[
   P''(x_0)=s-\sum_{j=2}^{N}j^2 b_j
      \leq s-4H=4-3s<0 .
\]
This proves the strict inequality.
\end{proof}

\begin{lemma}\label{lem:return}
For a finite subset \(Z\) of \(\T\), an integer \(N\geq0\) and \(q<1\),
there exists an integer \(k>N\) with \(\cos(kz)>q\) for every \(z\in Z\).
\end{lemma}
\begin{proof}
For \(Z=\varnothing\), take \(k=N+1\). Otherwise write \(Z=\{z_1,\ldots,z_r\}\).
Choose an integer \(M\geq3\) with \(\cos(2\pi/M)>q\).
Partition \([0,1)^r\) into \(M^r\) cubes of side \(1/M\). Two of the
\(M^r+1\) points
\[
 j(N+1)(z_1,\ldots,z_r)/(2\pi)\pmod{1},\qquad 0\leq j\leq M^r,
\]
lie in the same cube. Multiplying the positive difference of their indices by
\(N+1\) gives \(k>N\). Each \(kz_i\) has distance less than \(2\pi/M\) from
\(2\pi\mathbb Z\), as required.
\end{proof}

\begin{proposition}\label{prop:improve}
If \(P\in\F_N(a)\) and \(|a|>4/3\), there is an admissible polynomial of
larger degree with a strictly smaller value at zero.
\end{proposition}
\begin{proof}
Choose \(s-1<c<H\) by Lemma~\ref{lem:mass}, where \(s=|a|\).
The zero set \(Z\) of \(P\) on \(\T\) is finite. Indeed, multiplying its
Laurent expansion by \(e^{iNx}\) gives an ordinary polynomial in \(e^{ix}\),
and the constant Fourier coefficient of \(P\) is \(1\). Apply
Lemma~\ref{lem:return} with \(q=(s-1)/c\). The polynomial
\[
 G(x)=1+a\cos x+c\cos(kx)
\]
is positive on \(Z\), since there \(G(x)\geq 1-s+c\cos(kx)>0\).
On the compact set \(K=\{G\leq0\}\), the function \(P\) is strictly
positive. If \(K\) is nonempty, set \(m=\min_K P>0\) and
\(B=\max_K|G|\). For \(0<\varepsilon<m/(m+B)\),
\((1-\varepsilon)P+\varepsilon G\geq(1-\varepsilon)m-\varepsilon B>0\)
on \(K\). Outside \(K\), any \(0<\varepsilon<1\) gives nonnegativity.
This latter choice also covers \(K=\varnothing\).

The resulting \(P_\varepsilon=(1-\varepsilon)P+\varepsilon G\) preserves
the constant and first coefficients. Each old higher coefficient is
multiplied by \(1-\varepsilon\) and the new coefficient at \(k>N\) is
\(\varepsilon c>0\). Finally,
\(P_\varepsilon(0)-P(0)=\varepsilon(c-H)<0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{prop:improve} shows \(\alpha(a)<P(0)\) for every admissible
polynomial when \(|a|>4/3\). For a fixed admissible degree the feasible
coefficient set is compact. Pointwise nonnegativity and the coefficient
inequalities are closed conditions. Fourier coefficient extraction gives
\(
 |b_j|\leq \pi^{-1}\int_0^{2\pi}P(x)\,dx=2
\)
because \(P\geq0\) and its mean is \(1\). Hence \(P(0)\) takes a minimum
on the fixed-degree class, proving the strict inequality for \(\alpha_N(a)\).

For \(|a|\leq1\), the polynomial \(1+a\cos x\) realizes the lower bound
\(f(0)\geq 1+a\) from \eqref{eq:class}. For \(1\leq s=|a|\leq4/3\), set
\(Q(x)=1+a\cos x+(s-1)\cos(2x)\). With \(u=\operatorname{sgn}(a)\cos x\),
\[
   Q(x)=(1+u)\bigl(2-s+2(s-1)u\bigr)\geq0 ,
\]
since the second factor is at least \(4-3s\). If \(a>0\), then
\(0\leq f(\pi)\leq1-a+\sum_{j\geq2}b_j\), so \(f(0)\geq2a=Q(0)\).
If \(a<0\), then \(Q(0)=0\), the lower bound from \(f\geq0\).
\end{proof}

The specific value \(37/20=1.85\) has finite competitors. For instance,
with \(t=\cos x\), define
\[
  P(x)=\bigl[10+148t^2(1+t)(4t^2+2t-1)^2\bigr]/1120 .
\]
This polynomial is positive. Its cosine coefficients, in increasing order
starting with the constant, are
\((1120,2072,1702,1221,740,370,148,37)/1120\).
Theorem~\ref{th:main} therefore gives a strict gap at every admissible degree.

The lead-in to Question~2 in \cite[p.~158]{R07} also describes finite
attainment on \((-3/4,\sqrt{2})\). To isolate the overlap with
Theorem~\ref{th:main}, take \(a=7/5\), so \(4/3<7/5<\sqrt2\). In this case
there is even a strictly positive quadratic competitor,
\[
  1+\tfrac75\cos x+\tfrac12\cos(2x)
  =(\cos x+\tfrac7{10})^2+\tfrac1{100}.
\]
Proposition~\ref{prop:improve} improves every finite competitor at this
parameter. The finite-attainment assertion in the lead-in thus fails at \(7/5\).

\section{Landau's infimum}
For a nonnegative cosine polynomial
\(T(x)=\sum_{j=0}^N A_j\cos(jx)\) with \(0<A_0<A_1\) and
\(A_j\geq0\) for \(j\geq2\), define
\[
 L(T)=\frac{\sum_{j=1}^N A_j}{(\sqrt{A_1}-\sqrt{A_0})^2},
 \qquad V=\inf_T L(T).
\]
This is the Landau extremal quantity considered in \cite{R07,MT,BR}.
Tan studies the minima at degrees seven and eight \cite{Tan}.

\begin{corollary}\label{cor:landau}
Every admissible polynomial \(T\) satisfies \(L(T)>V\).
\end{corollary}
\begin{proof}
Normalize by \(A_0\) and put \(a=A_1/A_0>1\). The ratio becomes
\((T(0)/A_0-1)/(\sqrt a-1)^2\). If \(a>4/3\), Proposition~\ref{prop:improve}
strictly decreases this ratio. For \(1<a\leq4/3\), the numerator is at
least \(a\), so
\[
 L(T)\geq(1-a^{-1/2})^{-2}>49,
\]
where \(a^{-1/2}\geq\sqrt3/2>6/7\). Landau's cubic
\(5+8\cos x+4\cos(2x)+\cos(3x)=(1+\cos x)(1+2\cos x)^2\)
has ratio \(13(13+4\sqrt{10})/9<40\). This proves the claim in the
remaining range.
\end{proof}

\begin{proposition}\label{prop:certificate}
\(V<34.488157\).
\end{proposition}
\begin{proof}
Use the integers \(u_0,\ldots,u_{126}\) in Appendix~\ref{app:certificate},
and set \(D=558390045\). The polynomial
\begin{equation}\label{eq:sos}
 T(x)=\left|\sum_{j=0}^{126}u_je^{ijx}\right|^2+
             D\left|\sum_{j=0}^{126}e^{ijx}\right|^2
\end{equation}
is nonnegative for real \(x\). For \(0\leq k\leq126\), set
\[
 C_k=\sum_{j=0}^{126-k}u_j u_{j+k}+(127-k)D .
\]
Expansion gives \(A_0=C_0\) and \(A_k=2C_k\) for \(k\geq1\). The resulting
integer quantities are
\[
 \begin{aligned}
 A_0 &= 100000000068522766698,& A_1 &= 173754051432156542910,\\
 \sum_{k=1}^{126} A_k &= 349104688395918049548,&
 \min_{2\leq k\leq126}A_k &= 0 .
 \end{aligned}
\]
In particular \(T\) is admissible. The difference
\(d=\lfloor\sqrt{A_1}\rfloor-\lceil\sqrt{A_0}\rceil=3181580001\)
is positive and at most \(\sqrt{A_1}-\sqrt{A_0}\). Integer comparison gives
\[
 V\leq L(T)\leq\frac{\sum_{k=1}^{126}A_k}{d^2}
   =\frac{12929803273922890724}{374905603806042963}
   <\frac{34488157}{1000000} .\qedhere
\]
\end{proof}

Mossinghoff and Trudgian obtained \(V<34.4889920009\)
\cite[Theorem~2]{MT}. Broucke and R\'ev\'esz report this upper bound in
\cite[\S2]{BR}. To find \eqref{eq:sos}, the search minimized the tail mass on
a finite grid, refined the grid near local minima, and rounded a numerical
spectral factor to integers. Adding the second squared modulus gives
nonnegative cosine coefficients. The formula and integer vector suffice to
verify Proposition~\ref{prop:certificate} independently of this search.

\subsection*{Mathematical software and data availability}
The supplementary archive is available with the earlier version of this
preprint on \href{https://doi.org/10.6084/m9.figshare.35124661.v1}{Figshare
(doi:10.6084/m9.figshare.35124661.v1)}.
It contains a Lean~4.19.0 formalization with its
mathlib revision pinned, and a Python~3 integer verifier. Lean verifies
Theorem~\ref{th:main}, the existence of a strictly improving finite
competitor, and the examples \(37/20\) and \(7/5\). The formalization proves
Lemma~\ref{lem:mass} by a local cosine bound and obtains a returning
frequency by compactness. Its principal statements use the standard Lean
axioms of propositional extensionality, classical choice and quotient
soundness. The Python script verifies Proposition~\ref{prop:certificate}
using the standard library. Corollary~\ref{cor:landau} has the analytic
proof given above. The numerical search used NumPy and SciPy.

\clearpage
\appendix
\section{Integer certificate}\label{app:certificate}
Each row starts at the index \(j\) in the first column and gives consecutive
coefficients \(u_j,u_{j+1},\ldots\) for \eqref{eq:sos}. The last row ends at
\(u_{126}\). From these data the autocorrelation formula in
Proposition~\ref{prop:certificate} checks every sign and the final rational
inequality using integers alone.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r@{\hspace{10pt}}rrrrrr}
\toprule
\(j\)&\(u_j\)&\(u_{j+1}\)&\(u_{j+2}\)&\(u_{j+3}\)&\(u_{j+4}\)&\(u_{j+5}\)\\
\midrule
0 & \(187418406\) & \(1028242051\) & \(2860089560\) & \(5076483931\) & \(6102281022\) & \(4800849062\) \\
6 & \(1939777431\) & \(-340687760\) & \(-757458505\) & \(-32780078\) & \(375771474\) & \(102298712\) \\
12 & \(-181323106\) & \(-68142371\) & \(108325644\) & \(47302448\) & \(-72258229\) & \(-31773022\) \\
18 & \(53715855\) & \(23076263\) & \(-38162445\) & \(-16232869\) & \(30950461\) & \(10038316\) \\
24 & \(-22222574\) & \(-6993330\) & \(18925016\) & \(3041165\) & \(-14345141\) & \(-780323\) \\
30 & \(11355740\) & \(-473761\) & \(-9863255\) & \(2928729\) & \(6599946\) & \(-2054880\) \\
36 & \(-6441560\) & \(4013882\) & \(3616188\) & \(-2840336\) & \(-3380232\) & \(3479470\) \\
42 & \(2104085\) & \(-3492168\) & \(-641445\) & \(2271785\) & \(1321237\) & \(-3472719\) \\
48 & \(858634\) & \(1407922\) & \(539254\) & \(-2701490\) & \(1129799\) & \(1392475\) \\
54 & \(-797567\) & \(-1113703\) & \(516404\) & \(1681120\) & \(-1852037\) & \(153474\) \\
60 & \(152264\) & \(1441232\) & \(-2004280\) & \(534450\) & \(482572\) & \(423503\) \\
66 & \(-1221248\) & \(143871\) & \(1279033\) & \(-990858\) & \(-57785\) & \(-229162\) \\
72 & \(1448246\) & \(-1538761\) & \(432767\) & \(-32417\) & \(855251\) & \(-1224024\) \\
78 & \(264314\) & \(655588\) & \(-336345\) & \(-251517\) & \(-210054\) & \(1118593\) \\
84 & \(-1082073\) & \(360604\) & \(-325282\) & \(1052869\) & \(-1227666\) & \(439024\) \\
90 & \(151429\) & \(199834\) & \(-589668\) & \(55051\) & \(817804\) & \(-897635\) \\
96 & \(368101\) & \(-304888\) & \(856033\) & \(-1084320\) & \(604009\) & \(-171439\) \\
102 & \(370713\) & \(-666014\) & \(353913\) & \(278404\) & \(-456378\) & \(181047\) \\
108 & \(-144553\) & \(564579\) & \(-869105\) & \(671590\) & \(-362521\) & \(438971\) \\
114 & \(-714093\) & \(646288\) & \(-183706\) & \(-171476\) & \(115644\) & \(64552\) \\
120 & \(50469\) & \(-440165\) & \(732160\) & \(-686035\) & \(410882\) & \(-151908\) \\
126 & \(27688\) \\
\bottomrule
\end{tabular}
\end{center}

\begin{thebibliography}{9}
\raggedright
\bibitem{A92} V. V. Arestov, On extremal properties of the nonnegative
trigonometric polynomials, \emph{Trudy Inst. Mat. i Mekh. UrO RAN}
\textbf{1} (1992), 50--70 (in Russian).
\href{https://www.mathnet.ru/eng/timm448}{Math-Net.Ru}.
\bibitem{AK90} V. V. Arestov and V. P. Kondrat'ev, Certain extremal problem
for nonnegative trigonometric polynomials, \emph{Math. Notes} \textbf{47}
(1990), 10--20.
\href{https://doi.org/10.1007/BF01157278}{doi:10.1007/BF01157278}.
\bibitem{BR} F. Broucke and Sz. Gy. R\'ev\'esz,
On Landau's “local method” for obtaining zero-free regions,
\href{https://arxiv.org/abs/2611.03356}{arXiv:2611.03356} (2026).
\bibitem{MT} M. J. Mossinghoff and T. S. Trudgian,
Nonnegative trigonometric polynomials and a zero-free region for the Riemann
zeta-function, \emph{J. Number Theory} \textbf{157} (2015), 329--349.
\href{https://doi.org/10.1016/j.jnt.2015.05.010}{doi:10.1016/j.jnt.2015.05.010}.
\bibitem{R95} Sz. Gy. R\'ev\'esz,
Minimization of maxima of nonnegative and positive definite cosine polynomials
with prescribed first coefficients, \emph{Acta Sci. Math. (Szeged)}
\textbf{60} (1995), 589--608.
\href{https://www.acta.hu/download.phtml?id=2332}{Full text}.
\bibitem{R07} Sz. R\'ev\'esz, On some extremal problems of Landau,
\emph{Serdica Math. J.} \textbf{33} (2007), 125--162.
\href{https://www.renyi.hu/~revesz/ChakalovLandauSerdica.pdf}{Full text}.
\bibitem{Tan} H. S. Tan, Optimal cosine polynomials for Riemann zeta zero-free
region, \href{https://arxiv.org/abs/2411.01385v2}{arXiv:2411.01385v2} (2025).
\end{thebibliography}
\end{document}